\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Exponential fibers of hypertree cross-ratios and restricted singlet measurements},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}}
\title[Exponential fibers of hypertree cross-ratios]{Exponential fibers of hypertree cross-ratios and restricted singlet measurements}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 12, 2026}
\keywords{graphical scattering equations, hypertree, Pluecker coordinates, rank two, singlet measurements}
\begin{document}

\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\U}{\operatorname{U}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\M}{\mathcal M}
\newcommand{\kine}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\ii}{\mathrm i}
\newcommand{\br}[2]{[#1,#2]}
\newcommand{\PF}{\operatorname{Pf}}
\begin{abstract}
Graphical cross-ratios recover a generic configuration of
labeled points on the line for every hypertree of triples.
Global reconstruction fails. An irreducible hypertree on
17 labels has a fiber of two rational configurations, disproving
Conjecture 8.6 in version 3 of the paper by Betti, Borovik,
Finkel, Sturmfels and Zacovic.
An irreducible hypertree on $18k+4$ labels has a fiber of
exactly $2^k$ points. The ambiguity comes from two projections
of a configuration of isotropic lines in symplectic four-space.
For qubit spinors with pairwise distinct projective classes,
we show that coherent singlet pairings on
the graph at two copies already give every balanced edge ratio.
All $2^k$ choices can agree even on the unnormalized
restricted singlet data at every multiplicity. After collective
twirling they are separable states with the same edge marginals.
Disjoint three-site observables read the $k$ choices with
uniformly positive bias.
\end{abstract}
\maketitle

\section{The question}

Let $G$ be a simple graph on $n$ labels with edge set $E$.
Write $B$ for its unsigned vertex by edge incidence matrix,
and $\kine=\ker_{\ZZ}B$. Represent a point of $\M_{0,n}$ by
nonzero columns $v_i\in\CC^2$, no two proportional, up to a
common linear change of basis and separate column scalings.
Write $p_{ij}=\br{v_i}{v_j}=\det(v_i,v_j)$ and give each
edge the orientation $i<j$ in products. The recorded data are
\begin{equation}\label{cr}
 \phi_G(v)=\left(\prod_{ij\in E}p_{ij}^{u_{ij}}\right)_{u\in\kine}.
\end{equation}
A lattice basis suffices. This is the graphical cross-ratio
map of \cite[(32), Definition 5.2]{GSE}. The condition of
\emph{topological copiousness} asks that this be an embedding,
i.e. an isomorphism onto a locally closed subvariety.

A hypertree here means $n-2$ triples covering every label at
least twice with
\[
  \delta(S)=\left|\bigcup_{t\in S}t\right|-|S|\ge 2
                      \qquad(S\ne\varnothing).
\]
It is irreducible when $\delta(S)\ge3$ for $2\le |S|\le n-3$.
We use the graph consisting of all pairs of the triples.
See Castravet and Tevelev \cite{CT}, Early, Pfister and
Sturmfels \cite[\S5]{EPS}, and \cite[\S8]{GSE}.
The graph is connected and even remains connected on deletion
of any one vertex. Indeed if it split into two nonempty parts
after a deletion, the triples could be partitioned between
the two parts with at most one common label. This would give
total slack at least $2+2-1=3$. The graph contains triangles.

\begin{theorem}\label{main}
For every hypertree of triples, $\phi_G$ is generically
one-to-one. The following failures occur for irreducible
hypertrees.
\begin{enumerate}
\item There is a fiber consisting of exactly two rational
      points at $n=17$.
\item For every $k\ge1$ there is a fiber of exactly $2^k$
      points at $n=18k+4$. The points can all be taken over
      $\QQ(\ii)$. These fibers are reduced.
\end{enumerate}
\end{theorem}

Thus \cite[v3, Conjecture 8.6]{GSE} fails. The generic computations
for $n\le 10$ reported there are consistent with the first
sentence. We make no minimality claim for $17$. The arithmetic
and statistical statements here concern the cross-ratio
map itself. Counting critical points of a logarithmic
function on its image is a different question.

\begin{theorem}\label{quantum}
On every hypertree, let the qubit spinors have pairwise
distinct projective classes. Projective coherent graph
singlet data on two copies of their product recover
precisely \eqref{cr}. In the second family of Theorem~\ref{main},
one can choose representatives for which all unnormalized
graph singlet compressions agree, for arbitrary nonnegative
multiplicities at the vertices. The $2^k$ single-copy
collective unitary averages are pairwise distinct, fully
separable and have identical two-qubit marginals on every
edge. There are $k$ disjoint triples, one per bit, with a
norm-one or smaller invariant observable having expectation
of the indicated sign and magnitude greater than $1/20$.
\end{theorem}

We define the data and the common-rotation model precisely
in Section~\ref{measure}. In particular the indistinguishability
statement has a specified family of tests.

\section{The fixed-bracket fiber}

Two edge arrays in $(\CC^*)^E$ have the same data in
\eqref{cr} exactly when one can be obtained from the other by
vertex scalings $p_{ij}\mapsto d_i d_jp_{ij}$. This follows
by integer diagonalization of $B$, since power maps on
$\CC^*$ are surjective. In the connected nonbipartite case the
remaining scalings fixing the edge array are the constant
signs. Consequently a fiber can be computed by fixing
\emph{all} the edge minors and taking solutions modulo
$\SL_2$. A common $\GL_2$ determinant can be absorbed in
the vertex scalings. The two signs already act by $\SL_2$.

This description also works locally for infinitesimal
solutions. In the ratio of a deformed array to the fixed
one the character equations solve for vertex scalings, as
above, now taking power roots near one. They are unique
there. Fixing the actual vectors on one edge with specified
nonzero determinant then fixes the $\SL_2$ freedom. These
local choices also follow by taking logarithms of the ratios.

For a triple $(i,j,l)$ the two scalar rows of any realizing
matrix belong to the kernel $K$ of the relations
\begin{equation}\label{rel}
           p_{jl}x_i+p_{li}x_j+p_{ij}x_l=0 .
\end{equation}
Castravet and Tevelev \cite[Definition 1.2 and Proposition 8.1]{CT}
give the hypertree inequalities and a determinantal description
of the hypertree divisor. Early, Pfister and Sturmfels
\cite[\S5]{EPS} identify the rows in \eqref{rel} as spanning
the kernel of the two-row configuration matrix for a generic
configuration. We give a direct proof of this generic rank
statement below and use the same rows at exceptional fibers.
Choose a basis of $K$, write it as the rows of a matrix
with columns $s_i\in\CC^r$, and let $r=\dim K$.
A solution up to $\SL_2$ is exactly a decomposable
alternating form $h$ on $\CC^r$ with
\begin{equation}\label{lift}
    h(s_i,s_j)=p_{ij}\quad(ij\in E),\qquad
    h(s_i,s_j)\ne0\quad(i\ne j).
\end{equation}
Indeed the two rows give linear forms on $\CC^r$ and we
take their exterior product. Conversely any two factorizations
of a nonzero decomposable form differ by $\SL_2$. The
charts given by a nonzero minor provide regular local
inverses for this construction. This is a rank-two
skew matrix completion with extra linear equations from the
triangles. For the generic completion matroid see \cite{Bern}.

\begin{lemma}\label{generic}
For every hypertree $r=2$ generically. Moreover every fiber
for which $r\le 3$ is a single reduced point if nonempty.
\end{lemma}
\begin{proof}
For a triple $t$ let $L_t$ be the two-plane of vectors supported
there with coordinate sum zero. The span for a collection of
triples has dimension equal to the number of its incident
vertices minus the number of connected components on those
vertices. It is the span of the edge differences. The slack
condition applied to each component therefore gives dimension
at least the number of triples plus one, for every nonempty
collection.

One can select independent representatives of the $L_t$
even after duplicating any one of the planes. Here is the
linear selection argument. For a finite list of spaces the
condition that each sublist spans at least its size suffices.
Induct on the list size. If a proper nonempty sublist attains
equality, solve first on it and then modulo its span.
Otherwise select any nonzero vector in one space and pass to
the quotient by it. Both steps preserve the inequalities
on the remaining list. This proves the assertion including
repetitions.

Thus general representatives are independent and their span
contains none of the individual planes. These are finitely
many simultaneous nonempty open conditions on a product of
vector spaces, by the duplication argument. In the sum-zero
space their span is a hyperplane. Its intersections with all
$L_t$ are independent lines. This remains true for a general
hyperplane, say $\sum z_i x_i=0$ with all $z_i$ distinct.
The lines are spanned by the rows in \eqref{rel} for columns
$(1,z_i)^T$. Thus the rank is $n-2$.

When $r=2$ a single edge fixes the form. For $r=3$ a nonzero
difference of forms would have a radical line. At most one
$s_i$ lies on it since all pairs project to independent
columns. Modulo the radical all the other columns would
represent the same projective point by connectivity, since
each edge pairs to zero under the difference. This contradicts
spanning. The linear equations already give uniqueness.
\end{proof}

\section{A symplectic criterion}

An isotropic representation here is a list of distinct
projective points $s_i\in\PP^3$ spanning $\PP^3$ with
$J(s_i,s_j)=0$ on each edge, for a nondegenerate alternating
form $J$. Further incidences are allowed. Every triangle then
lies on an isotropic projective line, since a totally isotropic
vector space has dimension at most two.

\begin{proposition}\label{criterion}
Let $G$ be connected, have an odd cycle, and stay connected
on removal of any one vertex. The following are equivalent
over $\CC$.
\begin{enumerate}
\item $\phi_G$ is noninjective.
\item $\phi_G$ has a noninjective differential somewhere.
\item $G$ admits an isotropic representation.
\end{enumerate}
The configurations in the first two assertions can differ.
\end{proposition}
\begin{proof}
For the first assertion fix equal edge brackets for two
inequivalent solutions $v,w$. Stack $s_i=(v_i,w_i)$.
The difference of the two area forms on the two summands
is symplectic and kills every edge. The stack cannot have
rank two, since then $w$ is a common linear transformation
of $v$. At rank three the restricted form has a radical
line and the connectivity argument in Lemma~\ref{generic}
applies verbatim. This gives the third assertion. For the
second assertion fix the edge brackets to first order and
stack $s_i=(v_i,\dot v_i)$. Now use the form
\[
     J((a,b),(c,d))=\br a d+\br b c .
\]
Rank two would mean an infinitesimal common change of basis.
Rank three is again impossible.

Conversely suppose we have the representation. A symplectic
splitting into two planes writes $J$ as a difference of
area forms. For a general splitting the projections onto
both planes send every prescribed pair of columns to
independent vectors. Indeed a general two-plane is
nondegenerate and complementary to each prescribed
two-plane, and taking the symplectic orthogonal is an
automorphism of the space of nondegenerate planes. The
two bracket arrays agree on the edges. If the resulting
configurations were equivalent, their fixed edge arrays
would give equivalence by $\SL_2$, impossible by rank four.

For the tangent assertion use instead a splitting into
complementary Lagrangian planes, putting $J$ in the displayed
cross form. A general Lagrangian plane is complementary to
every prescribed plane. For one prescribed plane the
Lagrangians meeting it are parametrized by the lines in that
plane and the Lagrangians containing such a line, of dimensions
one and one. The Lagrangian Grassmannian is irreducible of
dimension three, as is also seen from its description as
the smooth hyperplane section of the Klein quadric. Thus we
may project the $s_i$ to the first plane along the second,
obtaining a valid configuration. Their second coordinates
give a nontrivial infinitesimal deformation.
\end{proof}

The splitting proof identifies a geometric source of the
failure. A rank-four certificate of this kind gives
both a secant and a tangent obstruction, with no hypothesis
on the generic degree.

\section{Two finite blocks}\label{blocks}

We give all the input. Use consecutive labels from $0$.
Each character of a matrix row denotes $-1$, $0$ or $1$.
Use coordinates $12,13,14,23,24,34$ on alternating forms,
and take $J=(1,0,0,0,0,1)$.

\subsection{Seventeen labels}
The columns $s_i$ and triples are
\begin{verbatim}
00000000+++++++++
000+++++-0000++++
0++-00++000++00++
+0+--0-0+0+0+-00+

(0,4,5)   (0,9,10)  (0,13,14)  (1,5,7)    (1,9,11)
(1,14,15) (2,3,5)   (2,9,12)   (2,14,16)  (3,11,13)
(4,12,15) (6,8,11)  (6,10,15)  (7,10,16)  (7,8,12)
\end{verbatim}
Take
\[
 h=(3,-2,-4,-4,-2,-4),\qquad
 h'=(4,-2,-4,-4,-2,-3).
\]
Both Pfaffians $h_{12}h_{34}-h_{13}h_{24}+h_{14}h_{23}$
vanish and $h'-h=J$. The two projections can be written over
$\QQ$ using the rows
$(0,h_{12},h_{13},h_{14})$ and
$(-h_{12},0,h_{23},h_{24})/h_{12}$, and likewise for $h'$.
All two-column minors are nonzero. On labels $0,1,2,3$ their
six values in order are
\[
        (4,4,-2,-4,8,6)\quad\text{and}\quad(3,3,-1,-3,7,6).
\]
Thus even the ratio $p_{01}p_{23}/(p_{02}p_{13})$
differs. The edge brackets agree.

\subsection{Twenty-two labels}
For the larger block use
\begin{verbatim}
000000000+++++++++++++
0000+++++----00000++++
0+++--00000++-00++--00
+-0+-0-0+-0-0--0-0-0-0

(6,7,8)   (0,9,10)  (0,14,15) (0,20,21) (1,10,11)
(1,15,16) (2,5,7)   (2,10,12) (2,15,17) (2,19,21)
(3,4,7)   (3,13,15) (3,18,21) (4,12,14) (4,17,20)
(5,9,13)  (11,14,18) (5,16,20) (6,12,16) (8,13,19)
\end{verbatim}
The ordered quadruples
\[
                  L=(0,7,6,8),\qquad R=(5,14,11,18)
\]
lie on disjoint isotropic lines. The last three entries
in each make a marked triple. No other triple uses two
of the four labels in either quadruple.

\subsection{Finite checks and their implications}
The following data are sufficient to check the geometry.
In the relation and wedge columns for $22$ we have already
discarded \emph{both} marked triples.
\[
\begin{array}{rrrrr}
\toprule
 n&\min_{2\le |S|\le n-3}\delta(S)&
 \text{least valency in triples}&
 \rank\text{ of relations}&\dim\langle s_i\wedge s_j:ij\in E\rangle\\
\midrule
17&3&2&13&5\\
22&3&2&18&5\\
\bottomrule
\end{array}
\]
Here are reproduction instructions, also implemented in
\texttt{proofs/verify/hypertree.py} with integer operations only.
Compute the union of each nonempty subcollection by a bitwise
OR of the triple masks, and subtract the subcollection size
from the number of set bits. The minima at consecutive sizes
starting at one are
\[
  (2,3,\underbrace{4,\ldots,4}_{9},3,3,3,2)
   \quad\text{and}\quad
  (2,3,\underbrace{4,\ldots,4}_{13},3,3,3,3,2).
\]
Check that each four-row matrix has rank four and no
two columns are proportional. On each edge take the six
two-row determinants. Their first and last sum to zero.
For each retained triple take any pair of rows with a
nonzero minor and use the three signed minors as coefficients
of a relation on the triple. Check that it annihilates all
four rows. This is the row in \eqref{rel} up to a nonzero
scalar for \emph{every} projection retaining distinct
labels, since the triple spans a plane. Eliminate the
relation rows and the six-entry edge rows separately to
get the last two columns of the table. For $17$ one further
checks the values of $h,h'$ on all $\binom{17}2$ wedges.

Fix an edge array obtained by projecting the displayed
four-row matrix to two rows, with no two projected columns
proportional. A common nonzero multiplier of all edge
brackets can be absorbed into one projection row.
For these arrays the kernel in \eqref{rel} is exactly
the displayed row space. The edge conditions on the form cut out the
affine line $h+\CC J$ for any given solution $h$.
Since $\PF(J)=1$, this line cuts the cone of decomposable
forms in a scheme of length two. Two distinct solutions
therefore exhaust it and are reduced. This proves the claim
for $17$. For $22$ the same reasoning holds after either,
both or neither of the marked triples have been deleted.
In particular the values on the deleted edges are recovered
since $J$ kills them too. With both deletions the remaining
graph is connected and contains triangles, as can be checked
from the list. Connectivity can also be checked by following
the triples from $(0,9,10)$.

\section{Joining the blocks}

\begin{lemma}\label{join}
Take two irreducible hypertrees, each with an ordered
quadruple whose last three entries form a marked triple.
Suppose every other triple on that side meets the quadruple
in at most one label. Identify the quadruples in order and
remove both marked triples. The result is an irreducible
hypertree.
\end{lemma}
\begin{proof}
There are $n_1+n_2-4$ labels and $n_1+n_2-6$ triples.
Every affected label still occurs at least twice by
counting on both sides. A nonempty collection on one side
alone is proper there. For a mixed collection let $c$ be
the number of labels in both unions. Its slack is the sum
of the two slacks minus $c$. If one side is a single triple
then $c\le1$ and the total slack is at least three. Otherwise
both slacks are at least three, so only $c=4$ needs attention.
Then each deleted triple could be restored without adding
a label. Slack three on a side before restoration is possible
only if restoration gives the entire side. Thus total slack
two occurs only for the whole collection.
\end{proof}

Join $R$ of each copy of the second block to $L$ of the
next, deleting both marked triples there. The two
quadruples within a block are disjoint, so Lemma~\ref{join}
applies at each step. Fix an edge array whose restriction
to each block comes from a projection of its displayed
columns, with no two projected columns proportional. We
construct such arrays in \eqref{actual}. For this fixed array
each block has at most two choices up to $\SL_2$.
On a shared quadruple
all pair brackets are forced, including those on deleted
edges, since $J$ vanishes on the whole line. When compatible,
the columns can be identified uniquely by a change of basis
of determinant one. Indeed the first two are independent,
and brackets against them determine the other two. This
bounds the size of this fiber by $2^k$ for $k$ blocks. The same argument
for infinitesimal deformations gives reduced fibers whenever
the local choices are simple.

\subsection{Explicit spinors}
For $s=(x,y,z,w)^T$ put
\[
        a=(w+x,y+z)^T,\qquad b=(x,-z)^T.
\]
In these coordinates $J((a,b),(c,d))=\br a d+\br b c$.
Write $S=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
With $f$ running through $e_1,e_2,e_2-e_1,e_2+e_1$ in order,
the quadruples $L,R$ have respective coordinates $(f,0)$
and $(0,Sf)$. There are no other columns with $b=0$.

Fix
\[
 A_1=\begin{pmatrix}1&5\\3&2\end{pmatrix},\qquad
 A_{j+1}=A_j S,\qquad
 U_\epsilon=\begin{pmatrix}
       u+\epsilon\ii t&v\\ v&-u+\epsilon\ii t
      \end{pmatrix},\qquad u^2+v^2+t^2=1 .
\]
Choose a real unit vector $(u_j,v_j,t_j)$ and a sign
$\epsilon_j=\pm1$ in block $j$, writing $U_j$ for the resulting
unitary of determinant $-1$. The actual column there is
\begin{equation}\label{actual}
              U_1\cdots U_{j-1}(A_j a+U_j A_j b).
\end{equation}
The right quadruple agrees literally with the next left one.
For local columns the imaginary part of their bracket before
preceding unitaries is
\[
       \epsilon_j t_j\det(A_j)(\br a d+\br b c).
\]
Thus all edges have real brackets independent of the current
sign, and the previous unitaries contribute only $(-1)^{j-1}$.
All norms are also independent of all signs, since the
local choices are conjugate.

At $(u,v,t)=(2,3,6)/7$, for both $A=A_1,A_1 S$ the local
choices have all $231$ brackets nonzero, by substituting
$7Aa+\left(\begin{smallmatrix}2+6\ii&3\\3&-2+6\ii\end{smallmatrix}\right)Ab$
in the column list. For $t\ne0$ the two bracket forms differ
by a nonzero multiple of $J$ and therefore differ on the
list, which spans four-space. Distinctness within a block
persists on an open patch of the sphere.

New labels can be kept distinct from all previous ones.
At every new label $b\ne0$. As the parameters vary on this
patch the column $Aa+U_\epsilon Ab$ is not confined to any
complex line. Indeed applying a linear functional gives an
affine function of $u,v,t$. If identically zero on a patch,
all coefficients vanish. The coefficients of $u,v$ alone
require annihilating two independent real vectors
$(h_1,-h_2)^T,(h_2,h_1)^T$ with $h=Ab\ne0$. For finitely
many past histories we therefore need only avoid finitely
many closed sets with empty interior. Choose a rational
point in the remaining open patch by stereographic
coordinates. The parameter is chosen \emph{once} for all
histories at each step. Thus \eqref{actual} gives all
$2^k$ solutions over $\QQ(\ii)$ at $18k+4$ labels.
This completes Theorem~\ref{main}.

For a concrete four-block check use successive triples
\[
 (2,3,6)/7,\qquad(4,4,7)/9,\qquad
 (2,-6,9)/11,\qquad(3,4,12)/13 .
\]
The script checks all sixteen solutions with common
denominator $9009$. All $222$ edge values and $76$ squared
norms agree. All sixteen full bracket lists differ.
The fixed numerical choices illustrate distinctness.
For the uniform bias below use the nearby-parameter
construction around the first triple.

\section{Coherent singlet data}\label{measure}

At vertex $i$ take $m_i$ copies of a qubit with unit spinor
$w_i=v_i/\norm{v_i}$. Write $\Psi_{\bf m}$ for the product
of these kets. Pair all factors along allowed edges of
$G$. Associate to each pairing the product of corresponding
unit singlets $(\ket{01}-\ket{10})/\sqrt2$ in the indicated
orientations. Write $\D_{\bf m}$ for their span and
$P_{\bf m}$ for its orthogonal projection. If no pairing
exists take the zero space. The measured operator is
\begin{equation}\label{test}
       P_{\bf m}\proj{\Psi_{\bf m}}P_{\bf m}.
\end{equation}
It records coherences, including relative phases of the
overlaps with the tests. Its trace is the success probability.
Dropping the trace when it is nonzero gives projective data.
The pairing vectors need not be independent.

Equivalently one may first average by the \emph{same}
unitary $U\in\U(2)$ on every qubit, since the pairing vectors
all transform by the same power of $\det U$. Independent
rotations on separately prepared copies of a mixed state
would be a different experiment. Our single-copy Werner
states use one spinor per site and a collective Haar average.
They are fully separable by compactness of the separable set.

Each amplitude against a pairing is a known power of
$1/\sqrt2$ times
\[
              \frac{\prod_{ij\in E} p_{ij}^{b_{ij}}}
                   {\prod_i\norm{v_i}^{m_i}},\qquad
          b\in\ZZ_{\ge0}^E,\qquad Bb={\bf m}.
\]
Conversely every such $b$ is a pairing up to the assignment
of copies. This is the bracket construction of classical
invariant theory with a restricted set of edges. Compare
\cite{HMSV,HMSV2} for the complete graph. Ratios of amplitudes
give the characters for differences of such $b$ at the same
degrees. They determine the projected ray because the tests
span its space. The converse follows by taking overlaps.
The following integral statement explains why two copies
already suffice.

\begin{lemma}\label{two}
For every hypertree graph the lattice $\kine$ is generated
over $\ZZ$ by differences $b-b'$ with
$Bb=Bb'=2\mathbf 1$ and $b,b'\ge0$ integral.
\end{lemma}
\begin{proof}
For a nonempty independent vertex set $I$ each incident
triple contains just one of its members. There are at least
$2|I|$ such triples. By the slack inequality their union
has size at least $2|I|+2$, so $|N(I)|\ge |I|+2$.
In fact $|N(X)|>|X|$ for every proper nonempty vertex
set $X$, where neighbors are taken in the entire graph.
If $I=X\setminus N(X)$ is nonempty, use the disjoint
subsets $X\setminus I$ and $N(I)$ of $N(X)$, the second
outside $X$. Otherwise use connectivity.

In the bipartite double cover put an allowed arc $i\to j$
for every edge in each direction. Every arc lies in a
permutation supported on the allowed arcs, by Hall's theorem
on deleting its row and column. Sum one such permutation
matrix per arc to obtain an integer matrix $D$ positive
on the support, with all row and column sums equal.

Given $u\in\kine$, take $|u_e|$ copies of each edge with the
indicated sign. At every vertex pair the positive half-edges
with the negative ones. This decomposes the multiset into
alternating closed walks. Orient each walk and record its
signed arcs in a matrix $Z$ by directing every positive
edge as traversed and every negative edge \emph{opposite}
to traversal. At each vertex the signed row and column sums
vanish. Adding the two directions on each edge gives $u$.

For an adequately large integer $a$, both $aD$ and $aD+Z$
are nonnegative with the same regular margins. Repeated
Hall matching decomposes them into equally many supported
permutation matrices. Each permutation projects onto an
edge list of degree two at every vertex, with doubled edges
allowed. Subtraction gives the required integer expression.
\end{proof}

In particular the coherent two-copy data give all the
ratios in \eqref{cr}, without any choice of roots. For the
specific states in \eqref{actual} the columns have the same
norms and the same edge brackets across the entire family,
so even \eqref{test} is identical at every multiplicity.
The two-site swap expectation on an edge is
\[
        1-|p_{ij}|^2/(\norm{v_i}^2\norm{v_j}^2).
\]
It determines a twirled two-site marginal by the symmetric
and antisymmetric decomposition.

\subsection{Reading the bits}
Take labels $(0,9,10)$ in each block, which form one of the
retained triples. The selected triples are disjoint even
after joining. Let $C$ cyclically shift three tensor factors
to the left. The Hermitian operator $(C-C^*)/(2\ii)$ commutes
with the collective unitary and has norm at most one. Its
mean on a product of three unit kets $a,b,c$ is
\[
                 \Im(\ip a b\ip b c\ip c a),
\]
with the inner product linear on the right. This is the
imaginary part of a Bargmann invariant, measured by a
cycle test as in Oszmaniec, Brod and Galv\~ao \cite{OBG}.
Earlier unitaries
cancel and conjugation reverses the sign. At the center
$(2,3,6)/7$ and positive sign the two possible values are
\[
                   \frac{726}{4655},\qquad
                   \frac{6936}{131075}.
\]
They follow by direct evaluation of \eqref{actual} and
division by the three squared norms. Both exceed $1/20$.
Restrict the parameter neighborhood to keep this strict
inequality for both matrices. This proves Theorem~\ref{quantum}.

\begin{corollary}
A subfamily of exponential size has pairwise trace distance
at least $1-\exp(-k/3200)$ even though all the restricted
data agree.
\end{corollary}
\begin{proof}
Select binary words greedily, deleting Hamming balls of
radius $\lfloor k/4\rfloor$ at each step. Such a ball has
size at most $(4/3)^k 3^{k/4}$ by the binomial theorem.
For a pair of words measure the indicated observables on
the $l>k/4$ differing triples. Their outcomes are independent
even after the common average, since their conditional
distributions are invariant under the rotation. Multiply
the outcomes by the corresponding signs of the first word.
Under the two states the means are greater than $1/20$
or less than $-1/20$, respectively. For distributions $p,q$
of one such measurement the total variation distance is at
least $1/20$. By Cauchy--Schwarz on the sum of
$|\sqrt p-\sqrt q|(\sqrt p+\sqrt q)$ the coefficient
$\sum\sqrt{pq}$ is at most $\sqrt{1-1/400}$.
These coefficients multiply and dominate the sum of the
pointwise minima. Thus the total variation distance on the
whole list is at least $1-\exp(-l/800)$. Trace distance
dominates any measurement distance.
\end{proof}

\section{Evidence and scope}

The finite blocks were found by searching the rational
projective points with representatives in $\{-1,0,1\}^4$
for triples on isotropic lines. A numerical integer optimizer
suggested lists only. All claims about the lists use the
small integer checks above. From the source package root,
run \texttt{python3 -B proofs/check\_evidence.py} to reproduce
the finite calculations and check the archived proof records.
We claim neither the least
possible collision size nor an upper bound on fibers of all
hypertrees. The singlet result concerns specified subspaces
of measurements. It places no restriction on general
collective unitary invariant measurements.

\subsection*{Verification and disclosure}
The accompanying Lean~4 proofs verify irreducibility of
both incidence tables. For the specified 17-label example
they establish that the fiber has exactly two complex
points, each with a rational representative. Generic
injectivity, reducedness, the family with $2^k$ points
and the quantum results rely on the written proofs.

OpenAI Codex contributed extensively to the mathematical
arguments, formalization, computation and writing. This
preprint is primarily AI-generated and has not undergone
human review.

\end{document}